\documentclass[10pt,a4paper]{article}
\usepackage[margin=28mm,top=25mm,bottom=26mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks,pdfusetitle,
  pdfsubject={The two-distance case of Swanepoel's conjecture},
  pdfkeywords={two-distance sets, normed spaces, parallelotopes, Brunn-Minkowski}]{hyperref}

\newtheorem*{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\DeclareMathOperator{\vol}{vol}
\DeclareMathOperator{\conv}{conv}
\DeclareMathOperator{\diam}{diam}
\newcommand{\R}{\mathbb{R}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\card}[1]{\lvert #1\rvert}
\newcommand{\grid}{\{0,1,2\}^d}
\newcommand{\cube}{[-1,1]^d}
\title{Two distances in a finite-dimensional normed space}
\author{Wren Aquila}
\date{December 2026}
\makeatletter
\renewcommand{\@maketitle}{%
  \begin{center}
    {\LARGE\bfseries \@title\par}
    \vspace{10pt}
    {\large \@author\par}
    \vspace{3pt}
    \@date
  \end{center}}
\makeatother

\begin{document}
\maketitle

\begin{abstract}
A set determining at most two positive distances in a real normed space
of dimension $d\ge 1$ has at most $3^d$ points. Equality holds precisely for
ternary grids in the maximum norm, up to linear isometry, translation
and scaling. This proves the two-distance case of Swanepoel's conjecture.
When one distance exceeds twice the other, we expand each equilateral
class about all its points. Brunn--Minkowski bounds the volume even
when the resulting balls overlap.
\end{abstract}

\begin{center}
\small\textit{MSC 2020}\quad 52C10 (primary), 46B20, 52A21, 52A40 (secondary)
\end{center}

\section{The two-distance bound}

In the maximum norm on $\R^d$ the $3^d$ points of $\grid$ determine
only the distances $1$ and $2$ between distinct points. Swanepoel's conjecture
\cite[Conjecture~1]{swanepoel} predicts that a set determining exactly
$k$ positive distances in a real normed space of dimension $d$ has at
most $(k+1)^d$ points, with equality attainable precisely when the unit
ball is a parallelotope. Swanepoel proved this for normed planes and
for parallelotope unit balls \cite[Theorems~1 and~3]{swanepoel}.
For general bounds see Polyanskii \cite[Theorem~2]{polyanskii}
and Swanepoel's survey \cite[\S8]{survey}, where the conjecture is
Conjecture~15.

We prove the case $k=2$. Write $B$ for the closed unit ball.
A parallelotope is an invertible affine image of $\cube$.

\begin{theorem}
Let $X$ be a real normed space of dimension $d\ge 1$, and let $0<r\le 1$.
Suppose $S\subseteq X$ and $\norm{x-y}\in\{r,1\}$ for all distinct
$x,y\in S$. Then $S$ is finite and
\[
 \card{S}\le
 \begin{cases}
 (3-r)^d       & \text{if }0<r<1/2,\\
 (1+1/r)^d     & \text{if }1/2\le r\le 1.
 \end{cases}
\]
In particular $\card{S}\le 3^d$. Equality $\card{S}=3^d$ holds if and
only if $r=1/2$ and there are $a\in X$ and a linear isomorphism
$T\colon\R^d\to X$ such that
\[
 B=T\cube \qquad\text{and}\qquad S=a+\tfrac12 T\grid .
\]
\end{theorem}

For allowed distances $0<s\le L$, apply the theorem to $L^{-1}S$ with
$r=s/L$. Taking $s=L$ gives the bound $2^d$ for one distance, due to
Petty and Soltan \cite[\S3]{survey}.
The condition $T\cube=B$ makes $T$ a linear isometry from
$(\R^d,\norm{\cdot}_\infty)$ to $X$.

Two recent preprints treat dimension three. Correia \cite[Theorem~1 and Corollary~3]{correia}
obtained the bound $37$ in general and $27$ for $L/s\le 3$.
Tanaka \cite[Corollary~1.3]{tanaka} obtained $27$ for all ratios.
With the equality case of \cite[Corollary~3]{correia}, this settles
dimension three. The argument below treats all dimensions at once and
also identifies the extremal sets.
For $L/s>2$, Correia \cite[\S2]{correia} expands each equilateral
class about one point of its convex hull. We use every point of
the class as a centre of expansion.

\section{Proof of the theorem}

It suffices to prove the bounds for nonempty finite sets, since an
infinite set has arbitrarily large finite subsets. Write $\vol$ for
Lebesgue volume in linear coordinates. Set sums and differences use
independent choices of points, so $P-Q=\{p-q:p\in P,\ q\in Q\}$.

By Brunn--Minkowski (Lemma~\ref{lem:volume}), for compact $V$
and $\alpha,\beta>0$ we have
\begin{equation}\label{eq:volume}
 \vol(\alpha V-\beta V)\ge(\alpha+\beta)^d\vol V .
\end{equation}
If $\diam V\le D$, then $V-V\subseteq DB$, so
\begin{equation}\label{eq:diameter}
 2^d\vol V\le \vol(V-V)\le D^d\vol B .
\end{equation}
Ball boundaries have volume zero, since $(1-\varepsilon)B$ lies inside
the open unit ball and its volume tends to $\vol B$ as
$\varepsilon\downarrow 0$.

\newpage
\paragraph{Packing for $1/2\le r\le 1$.}
Following Swanepoel \cite[proof of Lemma~3]{swanepoel}, take
$V=S+\tfrac r2 B$. Its balls have disjoint interiors, since the centres
are at least $r$ apart. Thus $\vol V=\card{S}(r/2)^d\vol B$ and
$\diam V\le 1+r$. By \eqref{eq:diameter}, $\card{S}\le(1+1/r)^d$.

\paragraph{Expansion for $0<r<1/2$.}
The relation $\norm{x-y}\le r$ on $S$ is transitive, since two such
steps give a distance at most $2r<1$ \cite[Lemma~2]{swanepoel}.
It therefore partitions $S$ into classes. Distinct points within a class
are at distance $r$, and all distances between classes are $1$.

Fix a class $A$. We want to expand $A$ about each of its points
and place balls of radius $1/2$ at the resulting centres. Put
\[
 \lambda=\frac{1-r}{2r},\qquad
 K_A=A+\tfrac r2 B,\qquad
 U_A=(1+\lambda)K_A-\lambda K_A .
\]
Since $B$ is convex and centrally symmetric and $(1+2\lambda)r=1$,
we have
\[
 U_A=(1+\lambda)A-\lambda A+\tfrac12 B
    =\bigcup_{x,z\in A}\bigl(x+\lambda(x-z)+\tfrac12 B\bigr).
\]
The union runs over all ordered pairs, including $x=z$. The balls of
radius $1/2$ in $U_A$ may overlap. The balls of radius $r/2$ in $K_A$
have disjoint interiors, so applying \eqref{eq:volume} to the compact
set $K_A$ gives
\begin{equation}\label{eq:class}
 \vol U_A\ge (1+2\lambda)^d\vol K_A
 =r^{-d}\card{A}(r/2)^d\vol B=2^{-d}\card{A}\vol B .
\end{equation}

Thus $U_A$ has at least the volume of $\card{A}$ disjoint balls
of radius $1/2$, even for a singleton class.

For $x,z\in A$ and $y,w\in A'$ with $A\ne A'$, the reverse triangle
inequality gives
\[
 \norm{(1+\lambda)(x-y)-\lambda(z-w)}
 \ge (1+\lambda)\norm{x-y}-\lambda\norm{z-w}=1 .
\]
Balls from different classes therefore have disjoint interiors.
Their boundaries have volume zero, so the volumes add in
$U=\bigcup_A U_A$. Each point of the ball indexed by $x,z$
lies within $\lambda\norm{x-z}+1/2\le\lambda r+1/2=1-r/2$ of $x$.
Thus $\diam U\le 1+2(1-r/2)=3-r$. Combining \eqref{eq:class}
and \eqref{eq:diameter} gives
\[
 \card{S}\vol B\le 2^d\sum_A\vol U_A=2^d\vol U\le (3-r)^d\vol B .
\]

\paragraph{Equality.}
The two estimates force $r=1/2$ if $\card{S}=3^d$. We follow the
equality argument of Correia \cite[Corollary~3]{correia}, given there for
$d=3$. It goes back to Swanepoel's proof for the plane
\cite[proof of Theorem~3]{swanepoel}, which also ends with Groemer's lemma \cite[Hilfssatz~2]{groemer}.
Put $V=S+\tfrac14 B$ and take its convex hull
$C=\conv(S)+\tfrac14 B$.
The balls in $V$ have disjoint interiors. Since
$C-C=\conv(V-V)\subseteq\tfrac32 B$, we obtain
\[
 (3/2)^d\vol B=2^d\vol V\le 2^d\vol C\le\vol(C-C)\le(3/2)^d\vol B .
\]
Thus $V=C$ and $C-C=\tfrac32 B$. Indeed, a compact proper subset of a
convex body misses an open ball in the body, since the interior is
dense in it.
Equality in \eqref{eq:volume} for $C$ with $\alpha=\beta=1$ makes $C$
centrally symmetric about some $c$. Hence
$2(C-c)=C-C=\tfrac32 B$.

Put $K=\tfrac14 B$. Translating $V=C$ by $-c$ gives a tiling of $3K$
by the translates $x-c+K$ for $x\in S$. By Lemma~\ref{lem:tiling},
$K$ and hence $B$ are parallelotopes. Since $B$ is centred at the origin,
write $B=T\cube$ with $T$ linear and invertible. Applying $2T^{-1}$
and a translation gives a tiling of $[0,3]^d$ by translates of $[0,1]^d$.

Swanepoel \cite[proof of Theorem~1]{swanepoel} already noted the
uniqueness of the grid in the maximum norm, and Draisma, McAllister and
Nill prove it in their proof of the equality case of \cite[Theorem~1.2]{dmn}. Here it
follows by slicing.
Fix a tile and a coordinate direction. Choose a line in this direction
through the tile's interior, with each other coordinate avoiding all
tile endpoints in that coordinate. The line cuts the tiling into unit
intervals covering $[0,3]$. Their interiors are disjoint, since any
overlap there would be interior to both tiles. Their left endpoints
are $0,1,2$. Thus every lower corner belongs to $\grid$. The $3^d$
distinct corners exhaust the grid, and the centres are a common
translate of the corners. Undoing the change of coordinates gives
$S=a+\tfrac12 T\grid$. Conversely, this set has $3^d$ points and its
positive distances are $1/2$ and $1$.\hfill$\square$

\medskip
\noindent{\small The bound $\card{S}\le 3^d$ and the characterisation of
equality in the theorem have been formalised in Lean~4, using
Mathlib and Gorodzha's ConvexGeom library. The formal proof of the
characterisation takes a different route. The source files are at
\url{https://github.com/wrenaquila7-sys/two-distances-lean}.}

\newpage
\section{The tiling lemma}

We call a finite covering of a body by subsets with pairwise disjoint
interiors a \emph{tiling}, taking interiors in the affine hull of the
body. We prove the special case of Groemer's Hilfssatz~2
\cite[p.~76]{groemer} used by Draisma, McAllister and Nill
\cite[Theorem~3.2 and its application]{dmn}.

\begin{lemma}\label{lem:tiling}
Let $K$ be a compact convex body with nonempty interior in $\R^d$.
If finitely many translates of $K$ tile $3K$, then $K$ is a parallelotope.
\end{lemma}

\begin{proof}
For $d=1$ the body is an interval. Suppose $d\ge 2$ and write $D$ for
the set of translation vectors. Taking convex hulls gives
$3K=K+\conv D$. Maximising any linear functional on both sides shows
that it has the same maximum on $2K$ and $\conv D$. By separation,
$2K=\conv D$, so $K$ is a polytope.

\smallskip\noindent
\emph{Faces inherit tilings.}
Let $F$ be the face exposed on $K$ by a linear functional.
The tiles meeting $3F$ attain the same maximum as $3K$, so they meet
$3F$ in translates of $F$. If two such translates overlapped in their
relative interiors, the difference $u$ of the translation vectors
would be a difference of relative interior points of $F$. Extending
that segment slightly in $F$ gives $u=(1-\varepsilon)(x-y)$
with $x,y\in F$ and $0<\varepsilon<1$. Moving $x,y$ a fraction
$\varepsilon$ towards a common interior point of $K$ expresses $u$
as a difference of interior points of $K$, contradicting the tiling.

\smallskip\noindent
\emph{Edges and polygons.}
Let $[v,v+e]$ be an edge. The edge $[3v,3v+3e]$ is tiled by three
translates of it, so consecutive tiles have translation vectors
differing by $e$.
Since their interiors are disjoint, $e$ lies on the boundary of $K-K$.
Otherwise we could extend $e$ slightly in $K-K$ along its ray and
apply the same contraction argument. A supporting functional
$f_e$ at $e$ therefore satisfies
\[
 f_e(v+e)-f_e(v)=f_e(e)=\max_K f_e-\min_K f_e>0 .
\]
In particular it attains its minimum at $v$ and maximum at $v+e$.

Let $P$ be a two-dimensional face, possibly $K$ itself. In the tiling
of $3P$ take a subdivision point inside a boundary edge. Each tile
touching the supporting line meets it in a full translate of the
corresponding edge of $P$. Exactly two such intervals meet at the
point. By finiteness only those two polygons occur near it, so the
angles at the two ends of the edge of $P$ sum to $\pi$. Summing over
the $m$ edges gives $2(m-2)\pi=m\pi$. Thus $m=4$, and the angle
condition makes opposite edges parallel.

\smallskip\noindent
\emph{Edges at a vertex.}
Fix a vertex $v$ and direct all incident edges away from it. For each
outgoing vector $e$ we have $f_e(g)\ge 0$ for every outgoing vector $g$.
If $g\ne e$ shares a two-dimensional face with $e$, its fourth vertex
$v+e+g$ gives $f_e(g)=0$ by maximality at $v+e$.

Separate $v$ from the convex hull of the other vertices by a
linear functional $h$ with $h(w-v)>0$ for each such vertex $w$.
The section of the cone of directions at $v$ by $h=1$ is the vertex figure
\[
 Q=\conv\{(w-v)/h(w-v):w\text{ a vertex of }K,\ w\ne v\}.
\]
Its vertices correspond to edges at $v$, and its edges to
two-dimensional faces through $v$. Indeed, if $\ell$ has maximum $b$
on $Q$, then $(\ell-bh)(x-v)\le 0$ supports $K$. Conversely, a
supporting inequality tight along an edge at $v$ restricts to one
on $Q$. Passing from a face of $Q$ to its cone raises the dimension
by one. Since $Q$ is the convex hull of its vertices, the edge
directions at any vertex of a polytope generate its cone of directions.

Apply this fact at $p=e/h(e)$ in $Q$. Writing $p_i$ for its neighbours,
we have for each $y\in Q$
\[
 y=p+\sum_i t_i(p_i-p),\qquad t_i\ge 0 .
\]
Since $f_e(p)>0$, $f_e(p_i)=0$ and $f_e(y)\ge 0$, we get $\sum_i t_i\le 1$.
Thus $Q$ is the convex hull of $p$ and its neighbours, with no other
vertices. Hence $f_e$ vanishes on all outgoing vectors except $e$.
This proves independence. They span $\R^d$ since $K$ has interior,
so every vertex has exactly $d$ edges.

Write the vectors at $v$ as $e_1,\ldots,e_d$. For $x=v+\sum_i s_i e_i$ in $K$,
\[
 0\le f_{e_i}(x)-f_{e_i}(v)=s_i f_{e_i}(e_i)\le f_{e_i}(e_i) .
\]
Thus $K$ lies in the box $v+\sum_i[0,1]e_i$. At $v+e_i$ the
outgoing vectors are $-e_i$ and the $e_j$ for $j\ne i$, by the
parallelograms and the edge count. Repeating this step along any
sequence of distinct indices reaches every corner of the box.
Convexity gives equality with the box.
\end{proof}

\newpage
\section{The volume inequality}

For completeness we give the needed form of Brunn--Minkowski
\cite[pp.~362--364]{gardner}.

\begin{lemma}\label{lem:volume}
Inequality \eqref{eq:volume} holds for every compact $V\subseteq\R^d$.
If $V$ is a convex body with nonempty interior and
$\vol(V-V)=2^d\vol V$, then $V$ is centrally symmetric.
\end{lemma}

\begin{proof}
For compact $P,Q$ and $0<t<1$ we first show
\begin{equation}\label{eq:bm}
 \vol((1-t)P+tQ)\ge(\vol P)^{1-t}(\vol Q)^t .
\end{equation}
The claim is trivial if either volume is zero. For axis-parallel
boxes, apply the weighted arithmetic-geometric mean inequality to
corresponding side lengths and multiply. For finite unions of such
boxes with disjoint interiors in each family, discard zero-volume
boxes and induct on the total number of boxes.

For the induction step use the Hadwiger--Ohmann cut. By symmetry
we may choose two boxes of $P$. Separate their interiors by $x_i=a$.
By continuity some $x_i=b$ divides $Q$ in the same volume proportions.
Each pair of corresponding parts has fewer boxes in total, since one
separated box drops out on each side. Their weighted sums lie on opposite sides of $x_i=(1-t)a+tb$,
so their volumes add. For parts of relative volume $\theta$, induction
gives the bound $\theta(\vol P)^{1-t}(\vol Q)^t$. Adding the bounds
for the two sides gives \eqref{eq:bm}.

Approximate each compact set from outside by the union of closed
dyadic cubes of side $2^{-n}$ meeting it. By compactness the weighted
sums decrease to the desired sum, so continuity from above proves
\eqref{eq:bm}. Taking $P=V$, $Q=-V$, $t=\beta/(\alpha+\beta)$ and
dilating by $\alpha+\beta$ proves \eqref{eq:volume}.

For the equality case translate $V$ to have centroid zero. Then $P=V$,
$Q=-V$ and $M=(P+Q)/2$ have equal positive volume. For a nonzero
linear functional $f$, let $F(s),G(s),H(s)$ be their respective
volume fractions in $\{f\le s\}$. Between the extreme levels the
derivatives are positive and continuous. In coordinates with $f(x)=x_1$
they are proportional to section volumes. Each such section meets the
interior, so membership is locally constant off its relative boundary,
a null set by contraction towards an interior point. Continuity follows
by dominated convergence. For $d=1$ the assertion is immediate.

For $0<u<1$ cut $P,Q$ at $a=F^{-1}(u)$ and $b=G^{-1}(u)$.
By \eqref{eq:bm} the midpoints of the closed lower parts occupy at
least a fraction $u$ of $M$ at or below level $(a+b)/2$. The upper
parts give at least $1-u$ at or above that level. Hence
$H((a+b)/2)=u$. Shifting the cuts gives
\[
 \sqrt{F(a+h)G(b-h)}\le H((a+b)/2)=u .
\]
The left side is maximal at $h=0$, so $F'(a)=G'(b)$. Thus $a$ and
$b$ have equal derivatives as functions of $u$ and differ by a
constant. Both means vanish, since
$\int_0^1 a(u)\,du=\int s\,dF(s)$ is $f$ at the centroid of $P$,
and likewise for $b$. Hence $a=b$. Letting $u$ tend to one shows
that $f$ has the same maximum on $P$ and $Q$. Separation now gives
$P=Q$.
\end{proof}

\end{document}